\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=28mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{21,65,93}
\usepackage[colorlinks=true,allcolors=linkink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A Noetherian domain with an infinite descending chain of completely prime ideals},pdfauthor={Riki Kase},pdfsubject={Noncommutative ring theory}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\small\textit{An infinite descending chain of completely prime ideals}\hfil Riki Kase\quad\thepage}%
  \let\@evenhead\@oddhead
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup\centering
    {\LARGE\bfseries\@title\par}\vspace{10pt}%
    {\large\@author\par}\vspace{10pt}%
  \endgroup}
\makeatother
\title{A Noetherian domain with an infinite\\descending chain of completely prime ideals}
\author{Riki Kase}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a single counterexample to all three parts of Test Problem~3
in the appendix of Goodearl and Warfield. We construct a left and right
Noetherian domain over $\mathbb Q$ whose nonzero proper two-sided ideals
form a strictly descending chain $P_0\supsetneq P_1\supsetneq\cdots$
with zero intersection. Every proper two-sided ideal is completely
prime. Each $P_n$ has infinite height, and there is no prime of height
one. The left and right primitive ideals are precisely the $P_n$.
Both module Krull dimensions are $\omega$, although every proper
quotient of either regular module has finite Krull dimension.
We construct the ring inside a union of simple rings of differential
operators. Recovering certain one-sided ideals from their contractions
to the preceding stage is the key to both Noetherianity and the
dimension bounds.
\end{abstract}

\begingroup\small
\par
\endgroup

\section{Introduction}

Goodearl and Warfield \cite[Appendix, Test Problem~3, p.~320]{GW}
ask whether a Noetherian ring satisfies the following conditions.
\begin{enumerate}
\renewcommand{\labelenumi}{(\alph{enumi})}
\item Every descending chain of prime ideals stabilizes.
\item Every prime ideal has finite height.
\item Every nonminimal prime contains a prime of height one.
\end{enumerate}
These conditions satisfy $(\mathrm{b})\Rightarrow(\mathrm{a})
\Rightarrow(\mathrm{c})$. Indeed, the first term of an infinite
strictly descending chain has infinite height. Under (a), given a
nonminimal prime $P$, choose a prime $Q$ minimal among the nonminimal
primes contained in $P$. Every prime strictly below $Q$ is minimal,
so $Q$ has height one.
For further discussion of (a), see \cite[p.~1101]{MM}.

Theorem~\ref{thm:main} gives a negative answer to all three questions
with a single domain.

All rings are associative with identity, and all modules are unital.
By an ideal we mean a two-sided ideal unless a side is specified.
A domain is a nonzero ring without zero divisors, possibly noncommutative.
An ideal $P$ is \emph{completely prime} if $R/P$ is a domain. In
particular $P$ is prime in the sense of products of ideals. A ring in
which every proper ideal is prime is called \emph{fully prime}.
We write $\mathbb N_0=\{0,1,\ldots\}$.

\begin{theorem}\label{thm:main}
There is a left and right Noetherian $\mathbb Q$-algebra $R$ which is a
domain and has the following properties.
\begin{enumerate}
\item The full list of ideals consists of $R$, $0$, and the terms of
a sequence
\[
 R\supsetneq P_0\supsetneq P_1\supsetneq P_2\supsetneq\cdots,
 \qquad \bigcap_{n\geq 0}P_n=0,\qquad P_n\ne 0.
\]
Every proper ideal is completely prime, $R/P_0\simeq\mathbb Q$, and
$IJ=I\cap J$ for all ideals $I,J$.
\item The left and right primitive spectra both equal
$\{P_n\mid n\in\mathbb N_0\}$. In particular $R$ has zero Jacobson radical
and is primitive on neither side.
\item The module Krull dimensions satisfy
\[
 \operatorname{Kdim}({}_R R)=\operatorname{Kdim}(R_R)=\omega.
\]
Every proper quotient of either regular module has finite module Krull
dimension, with the zero module assigned dimension $-1$.
\end{enumerate}
\end{theorem}

The chain in part~(1) disproves (a). For each fixed $n$, the chains
\[
 0\subsetneq P_{n+s}\subsetneq\cdots\subsetneq P_n
 \qquad(s\geq 1)
\]
have length $s+1$. Their lengths have no finite upper bound, so
every nonzero prime has infinite height. This disproves (b).
Since $0$ is the unique minimal prime, there is no prime of height
one. In particular, $P_0$ contains no such prime, so (c) fails as well.

Part~(3) gives the smallest possible module Krull dimension on each
side for a Noetherian ring with an infinite strictly descending chain
of prime ideals. Section~\ref{sec:lower} explains the general lower
bound and gives a direct proof for the ring constructed here.

It is natural to ask whether infinite height at a single prime
requires an infinite descending chain. In a companion paper
\cite{Height} we construct a different Noetherian domain in which
the prime ideals satisfy the descending chain condition while one
maximal ideal has infinite height. The arguments here are independent
of that construction.

Hirano \cite[Theorems~2 and~3]{Hi} constructs rings with prescribed
finite chains of completely prime ideals and an inverse limit with an
infinite descending chain accounting for all its nonzero proper
\emph{closed} ideals. Mazurek and Roszkowska \cite{MR} give chain
domains isomorphic to all their nonzero factor rings. Their examples
with infinite ordinal order type for the proper ideals under inclusion
have infinite strictly ascending chains. In Theorem~\ref{thm:main} the
classification covers all two-sided ideals, with no topology involved.
Both one-sided ideal lattices satisfy the ascending chain condition.
Part~(2) also bears on the primitivity question for fully prime rings.
In Section~\ref{sec:primitive} we compare the example with the theorem
stated in Tsutsui's conference report \cite{Ts}.

\subsection*{Outline of the construction}
We build simple Noetherian domains $D_i$ of differential operators, with
$D_0=\mathbb Q$ and $D_i\subseteq D_{i+1}$. There is a distinguished
operator $X_i\in D_{i+1}$ and an embedding $\varphi_i$ satisfying
$dX_i=X_i\varphi_i(d)$ for $d\in D_i$. Inside their union we form
\[
 S_i=D_i\oplus X_iS_{i+1},\qquad R=S_0,
\]
using only finite sums. The projection $S_i\to D_i$ restricts to a
truncation map on $R$. Its kernel $P_i$ consists of the sums supported
beyond stage $i$. Simplicity of the $D_i$ forces every nonzero ideal
of $R$ to contain one of these kernels and leads to the classification
in Proposition~\ref{prop:ideals}.

The difficulty is to prove one-sided Noetherianity through infinitely
many stages. For each $0\ne p\in R$ we first work sufficiently far along
the tower, say at $S_n$. A commutator with a suitable scalar detects
the highest order terms of $p$ at every later stage. This permits a
calculation with two derivations on each new block of variables
(Section~\ref{sec:step}). The calculation shows that certain one-sided
ideals in $D_{j+1}$ are generated by their contractions and gives two
cancellation rules modulo those ideals. These rules allow us to
encode submodules of $S_n/pS_n$ by increasing sequences of right ideals
of $D_n$ (Section~\ref{sec:sequences}). The same argument, with a
different choice of generators, applies to the opposite rings.
Section~\ref{sec:descent} then descends the finitely many remaining
steps to $R$. The dimension calculation uses the same sequences and
the same descent.

\section{The coefficient field and its derivations}\label{sec:fields}

\subsection{One block of variables}
Let $F$ be the rational function field over $\mathbb Q$ in the
algebraically independent variables
\[
 t_i,\quad G^{(i)}_{r,\ell}\qquad(i,r,\ell\in\mathbb N_0).
\]
Block $i$ consists of $t_i$ and the variables with superscript $i$.
Let $W_i$ be the field over $\mathbb Q$ generated by block $i$, and
$K_i$ the field over $\mathbb Q$ generated by the blocks of index
less than $i$. In particular $K_0=\mathbb Q$.

For the moment fix $i$, write $K=K_i$, $L=K_{i+1}$, and suppress the
block index. Put $g=G_{0,1}$. Define two derivations $\partial,\Delta$
on $F$, zero on every other block, by the rules
\begin{equation}\label{eq:der}
\begin{aligned}
 \partial t&=1, &\partial G_{r,\ell}&=G_{r,\ell+1},\\
 \Delta t&=G_{0,0}, &\Delta G_{r,0}&=G_{r+1,0},\\
 &&\Delta G_{r,\ell+1}&=\partial(\Delta G_{r,\ell})-gG_{r,\ell+1}.
\end{aligned}
\end{equation}
These prescriptions extend uniquely by the product and quotient
rules. With $[a,b]=ab-ba$, evaluation on the variables gives
\begin{equation}\label{eq:commder}
 [\Delta,\partial]=-g\partial.
\end{equation}
Within this block use the increasing sequence of fields
\[
 L_0=K,\quad L_1=K(t),\quad
 L_{r+2}=K(t,G_{s,\ell}\mid 0\le s\le r,\ \ell\ge0).
\]
Their union is $L$ and each is stable under $\partial$. By induction on
$\ell$ in \eqref{eq:der},
\begin{equation}\label{eq:next}
 \Delta G_{r,\ell}-G_{r+1,\ell}\in L_{r+2}.
\end{equation}
Indeed, taking $\partial$ preserves the preceding error term, and the
correction $gG_{r,\ell+1}$ belongs to this same field.

For $k\ge0$ use the following pairs of ordinary partial derivatives on
$L$ over $K$, with $\ell$ immaterial when $k=0$.
\[
\begin{array}{c|cc}
 k & P_{k,\ell} & Q_{k,\ell}\\ \hline
 0 & \partial/\partial t & \partial/\partial G_{0,0}\\
 r+1 & \partial/\partial G_{r,\ell} & \partial/\partial G_{r+1,\ell}
\end{array}
\]
The symbols $P_{k,\ell}$ for derivatives have two indices to distinguish
them from the ideals $P_n$.

\begin{lemma}\label{lem:constants}
The common kernel in $L_{k+1}$ of the $P_{k,\ell}$ is $L_k$. Each
$Q_{k,\ell}$ kills $L_{k+1}$ and all $\partial^j g$ for $j\ge0$, and
\[
 Q_{k,\ell}(\Delta f)=P_{k,\ell}(f)\qquad(f\in L_{k+1}).
\]
Moreover $\ker(\partial|_L)=K$.
\end{lemma}
\begin{proof}
In a rational function field of one variable over a field of
characteristic zero, a function with zero derivative is constant.
Indeed, for coprime nonzero polynomials $a,b$, the relation $a'b=ab'$
forces $a\mid a'$ and $b\mid b'$, so both polynomials are constant.
Applying this to the finitely many variables in a given function
proves the common kernel assertion. The claims for $Q_{k,\ell}$ follow
on the generators from \eqref{eq:der} and \eqref{eq:next}, since
$\partial^j g=G_{0,j+1}$. On $L_{k+1}$ the composition $Q_{k,\ell}\Delta$
satisfies the derivation rule because $Q_{k,\ell}$ vanishes there.

Finally, suppose $\partial f=0$. If row $r$ occurs in $f$, choose the
largest $\ell$ occurring in that row. In the expression for $\partial f$
the variable $G_{r,\ell+1}$ occurs only as the multiplier of the
ordinary partial derivative of $f$ with respect to $G_{r,\ell}$.
Differentiating with respect to $G_{r,\ell+1}$ shows that this partial
derivative vanishes. Hence $f$ can be written without $G_{r,\ell}$.
Repeated removal leaves $f\in K(t)$, where $\partial t=1$ gives the result.
\end{proof}

\subsection{Derivations across the blocks}
Restore the block indices, using $g_i=G^{(i)}_{0,1}$. Put
\begin{equation}\label{eq:h}
 h_0=0,\qquad h_{s+1}=t_s+\sum_{j<s}G^{(s)}_{2j+1,0}\,t_j\in K_{s+1}.
\end{equation}
For each $i$ define a derivation $\delta_i$ successively on the blocks
by
\begin{equation}\label{eq:global}
 \delta_i|_{W_m}=
 \begin{cases}
 0 & m<i,\\
 \partial_m|_{W_m}&m=i,\\
 c_{i,m}\Delta_m|_{W_m}&m>i,
 \end{cases}
 \qquad c_{i,m}=\delta_i(h_m)\quad(i<m).
\end{equation}
Since $h_m\in K_m$, this is a recursion on earlier blocks. Each
$\delta_i$ preserves every $K_m$ and kills $K_i$, so $c_{i,m}\in K_m$.

\begin{lemma}\label{lem:directions}
If $i<j$, then
\begin{equation}\label{eq:globalcomm}
 [\delta_i,\delta_j]=-c_{i,j}g_j\delta_j.
\end{equation}
Every $c_{i,n}$ with $i<n$ is nonzero. For $m<n$ the elements
$c_{0,n},\ldots,c_{m-1,n}$ are algebraically independent over $K_m$.
\end{lemma}
\begin{proof}
Both sides of \eqref{eq:globalcomm} vanish on $K_j$. On block $j$
use \eqref{eq:commder} and $\delta_j(c_{i,j})=0$. If $m>j$ and the
identity holds on $K_m$, apply the commutator to $u\in W_m$. The terms
in $\Delta_m^2u$ cancel, leaving
$[\delta_i,\delta_j](h_m)\Delta_m u$. The induction hypothesis at $h_m$
now gives \eqref{eq:globalcomm} on block $m$.

Write $n=s+1$. For $i<s$, the choice of odd rows in \eqref{eq:h} yields
\[
 c_{i,s+1}=c_{i,s}
 \left(G^{(s)}_{0,0}+\sum_{j<s}G^{(s)}_{2j+2,0}t_j\right)
 +\sum_{j<s}G^{(s)}_{2j+1,0}\delta_i(t_j).
\]
Over $K_s$ with the displayed even-row variables adjoined, this is an
affine change of the $s$ odd-row variables. Its matrix
$(\delta_i(t_j))_{i,j<s}$ is upper triangular with diagonal entries
$1$. Thus these $s$ elements are algebraically independent over that
field, which contains $K_m$ for every $m\le s$. Finally
\[
 c_{s,s+1}=1+\sum_{j<s}G^{(s)}_{2j+1,1}t_j\ne0.
\]
\end{proof}

\section{Differential operators at finite stages}\label{sec:finite}

\subsection{Normal forms}
Work in $\mathcal A=\operatorname{End}_{\mathbb Z}(F)^{\mathrm{op}}$,
identifying $f\in F$ with the image of the multiplication map by $f$.
Set $X_i=-\delta_i^{\mathrm{op}}$. The sign and the reversed order of
composition give
\begin{equation}\label{eq:operators}
 [X_i,f]=\delta_i(f),\qquad
 [X_i,X_j]=-X_jc_{i,j}g_j\quad(i<j).
\end{equation}
For the second equality use \eqref{eq:globalcomm}. The scalar occurs
on the right of $X_j$, a feature used to move operators across $X_j$.
This realization ensures associativity throughout.

For $0\le r\le n$ let $D_{r,n}$ be the subring generated by $K_n$ and
$X_r,\ldots,X_{n-1}$, and set $D_n=D_{0,n}$. Then $D_{n,n}=K_n$ and
$D_n\subseteq D_{n+1}$.

We record an elementary order argument for repeated use. For a
partially ordered set $L$ write $\mathcal F(L)$ for its nondecreasing
sequences indexed by $\mathbb N_0$, ordered coordinatewise. If $L$
satisfies the ascending chain condition (ACC), so does $\mathcal F(L)$.
Indeed, if $u_i(j)$ is nondecreasing in both indices, its diagonal is
eventually constant, say from index $N$. When $i,j\ge N$, bounding
$u_i(j)$ by the diagonal entries at $\min(i,j)$ and $\max(i,j)$ shows
it has that same constant value. Each of the remaining finitely many
columns $j<N$ stabilizes separately.

\begin{lemma}\label{lem:normal}
Each $D_n$ is a simple left and right Noetherian domain. It has a left
$K_n$-basis consisting of the ordered monomials
$X_{n-1}^{a_{n-1}}\cdots X_0^{a_0}$. The simultaneous centralizer in
$D_n$ of $t_0,\ldots,t_{n-1}$ is $K_n$.
\end{lemma}
\begin{proof}
For $r<n$ put $B=D_{r+1,n}$. Its elements commute with $t_r$, and
\eqref{eq:operators} gives $[X_r,B]\subseteq B$. Thus every element of
$D_{r,n}$ has an expression $\sum_{j=0}^m b_jX_r^j$ with $b_j\in B$.
Applying $u\mapsto[u,t_r]$ exactly $m$ times leaves $m!b_m$ because
$[X_r,t_r]=1$. This proves uniqueness and shows that the centralizer
of $t_r$ in $D_{r,n}$ is $B$. The same argument gives unique expressions
with coefficients on the right. Iteration proves the assertions on the
basis and the centralizer. Leading coefficients multiply in their given
order, so downward induction from $K_n$ proves the domain assertion.

For a right ideal $I$ in $D_{r,n}$ let $L_j(I)$ consist of the
coefficients of $X_r^j$ in elements of $I$ of degree at most $j$.
Right multiplication by $B$ shows that $L_j(I)$ is a right ideal
of $B$, and right multiplication by $X_r$ shows that the sequence
is nondecreasing. If $I\subseteq I'$ and all these coefficient
ideals agree, cancel the highest term of each element of $I'$ by an
element of $I$ and proceed by decreasing degree. This gives $I=I'$.
Thus the map to sequences preserves strict inclusions. The ACC argument
above proves right Noetherianity by downward induction. Using left
multiplication by $B$ and $X_r$ gives the same proof for left ideals.

Finally, starting with a nonzero element of a two-sided ideal in $D_n$,
take commutators successively with $t_0,\ldots,t_{n-1}$, each time as
many as the current highest exponent of $X_r$. The result is a nonzero
element of $K_n$, hence a unit.
\end{proof}

\subsection{Detecting an element by iterated commutators}
Write $H_h(u)=[u,h]$. For $h\in K_n$ this derivation lowers total
operator degree on $D_n$, since \eqref{eq:operators} replaces one
operator at a time by a scalar and reordering does not increase degree.
In particular $H_h$ is locally nilpotent there. For
$q\in\bigcup_n D_n$ we use the following condition, evaluated in
any stage containing both $q$ and $K_s$.
\[
 (\ast_s)\qquad \text{There exists }d\ge0\text{ such that }
 H_{h_s}^d(q)\in K_s^\times.
\]
When this holds, $H_{h_s}^{d+1}(q)=0$. We write $(\ast_s)$ also in the
opposite ring, where the $d$-fold commutator changes by $(-1)^d$.

\begin{lemma}\label{lem:detect}
Every $0\ne p\in D_m$ satisfies $(\ast_s)$ for every $s>m$.
The operator $X_j$ satisfies $(\ast_s)$ whenever $s>j$.
\end{lemma}
\begin{proof}
Let $d$ be the total degree of $p$. Replace the ordered monomials of
degree $d$ in its normal form by commutative monomials, retaining the
coefficients. This gives a nonzero homogeneous polynomial $f$ over
$K_m$. The iterated product rule gives
\[
 H_{h_s}^{d}(p)=d!\,f(c_{0,s},\ldots,c_{m-1,s}).
\]
In fact each surviving term differentiates every operator exactly once.
The right side is nonzero by Lemma~\ref{lem:directions}. For $X_j$
it suffices to use $[X_j,h_s]=c_{j,s}\ne0$ directly.
\end{proof}

\subsection{Moving through the new operator}
Fix $i\ge0$ and abbreviate $K=K_i$, $L=K_{i+1}$, $E=D_{i+1}$,
$X=X_i$, $g=g_i$. By \eqref{eq:operators}, $D_iX\subseteq XE$.
Cancellation determines a unital injective homomorphism
$\varphi_i\colon D_i\to E$ by
\begin{equation}\label{eq:move}
 dX=X\varphi_i(d),\qquad
 \varphi_i|_K=\mathrm{id},\qquad
 \varphi_i(X_a)=X_a-c_{a,i}g\quad(a<i).
\end{equation}

\begin{lemma}\label{lem:transport}
If $q\in D_i$ satisfies $(\ast_s)$ for $s\ge i$, the same commutator
condition holds for $\varphi_i(q)$ in $D_{\max(i+1,s)}$.
\end{lemma}
\begin{proof}
For $s=i$ this follows by applying $\varphi_i$ to the iterated
commutator, since it fixes $K_i$. Suppose $s>i$ and put $H=H_{h_s}$.
Then $H(X)=c_{i,s}\ne0$ and $H^2(X)=0$. Write $H^d(q)=a\in K_s^\times$
and let $e$ be the last index with $H^e(\varphi_i(q))\ne0$, which exists
by local nilpotence on $D_s$. The last nonzero derivatives of the two
sides of $qX=X\varphi_i(q)$ have orders $d+1$ and $e+1$, with values
\[
 (d+1)a c_{i,s},\qquad (e+1)c_{i,s}H^e(\varphi_i(q)).
\]
Both values are nonzero by the domain property. Thus $e=d$, and
cancellation gives $H^e(\varphi_i(q))=a$.
\end{proof}

\begin{lemma}\label{lem:basis}
Let $B$ be $D_i$ or $\varphi_i(D_i)$, let $T=X$, and let $\mathcal U$
be a basis of $L$ over $K$. As a left $B$-module,
\begin{equation}\label{eq:basis}
 E=\bigoplus_{\substack{e\ge0\\f\in\mathcal U}} B T^e f .
\end{equation}
The same assertion holds after replacing $B,E$ by their opposite rings
and taking $T=-X^{\mathrm{op}}$. With the scalars identified in each
case, $[T,f]=\partial_i(f)$ for $f\in L$.
\end{lemma}
\begin{proof}
In each case $B$ is generated by $K$ and the images $Z$ of the older
operators, possibly translated by scalars in $L$. For each such $Z$,
$[Z,L]\subseteq L$ and $[Z,T]$ lies in the ring generated by $L,T$.
The span on the right of \eqref{eq:basis} contains $1$ and is closed
under right multiplication by $L,T$ and the $Z$. Indeed,
$fT=Tf-\partial_i(f)$ moves $T$ to the left of a scalar, and moving
$Z$ to the left in $T^efZ$ leaves correction terms in the ring
generated by $L,T$. Coefficients in $K$ commute with $T$. These
generators give all of $E$.

Suppose there is a nontrivial relation with coefficients $b_{e,f}\in B$.
Choose one minimizing the largest total operator degree of its
coefficients, measured in the copy of $D_i$ or $D_i^{\mathrm{op}}$
isomorphic to $B$. For $j<i$, the scalar $t_j$ commutes with all
$T^ef$. Taking the commutator with $t_j$ lowers the coefficient degrees
and hence gives the trivial relation. Thus every coefficient commutes
with every such $t_j$. The isomorphism fixes $K$, so
Lemma~\ref{lem:normal} puts all the coefficients in $K$. Taking
commutators with $t_i$ as many times as the largest exponent of $T$
now contradicts the linear independence of $\mathcal U$ over $K$.
\end{proof}

Choose $1\in\mathcal U$. Expanding $u\in E$ with $B=\varphi_i(D_i)$
and multiplying by $X$ on the left gives, by \eqref{eq:move}, an
expansion of $Xu$ with $B=D_i$ using only positive powers of $T$.
Consequently
\begin{equation}\label{eq:disjoint}
 D_i\cap X_iD_{i+1}=0.
\end{equation}

\section{The ring and its two-sided ideals}\label{sec:ideals}

For $i\le j$ write $w_{i,j}=X_i\cdots X_{j-1}$ with $w_{i,i}=1$,
and set $w_j=w_{0,j}$. In $\bigcup_n D_n$ put
\begin{equation}\label{eq:tower}
 S_i=\sum_{j\ge i} w_{i,j}D_j,\qquad R=S_0.
\end{equation}
These sums have finite support and are direct as additive groups.
Indeed, in a finite relation with last index $j>i$, the last summand
lies in $X_{j-1}D_j$ by \eqref{eq:move}, and the preceding sum belongs
to $D_{j-1}$. Equation~\eqref{eq:disjoint} and cancellation force the
last coefficient to vanish.

We have $S_i=D_i\oplus X_iS_{i+1}$ and $S_i\subseteq S_{i+1}$.
To see the inclusion and closure under products, first truncate all
sums at a common last index $N$ and work backwards from $D_N$.
If the next truncated sum is a ring, it contains both $D_i$ and $X_i$,
and \eqref{eq:move} shows that $X_i$ times that ring is a two-sided
ideal in the current truncated sum. Passing to the union proves the
claims. Each $S_i$ is a domain. Projection onto $D_i$ is a ring
homomorphism, and its restriction to $R$ has the form
\begin{equation}\label{eq:truncation}
 \pi_i\left(\sum_j w_jd_j\right)=\sum_{j\le i}w_jd_j,\qquad
 P_i=\ker\pi_i=w_{i+1}S_{i+1}.
\end{equation}
In particular $\pi_i(R)\subseteq R$, so these are also unital
endomorphisms of $R$. The image is a subring of the domain $D_i$, and
$\pi_0(R)=D_0=\mathbb Q$. Thus each $P_i$ is completely prime. We have
$w_{i+1}\in P_i\setminus P_{i+1}$ and $\bigcap_i P_i=0$ by finite support.
Also $R$ is not finitely generated over $\mathbb Q$. Any finite
subset of $R$ lies in some $D_m$. By \eqref{eq:move},
$0\ne w_{m+1}=w_mX_m=X_m\varphi_m(w_m)\in X_mD_{m+1}$,
so $w_{m+1}\notin D_m$ by \eqref{eq:disjoint}.

\begin{proposition}\label{prop:ideals}
The $P_i$ exhaust the nonzero proper ideals of $R$. For any ideals
$I,J$ of $R$, one has $IJ=I\cap J$.
\end{proposition}
\begin{proof}
Let $J$ be an ideal and take $0\ne u\in J\cap D_m$. By simplicity of
$D_m$ and $uw_m\ne0$, choose $a_\nu,b_\nu\in D_m$ with
$\sum_\nu a_\nu uw_m b_\nu=1$. For every $t\in S_m$,
\begin{equation}\label{eq:force}
 w_m t=\sum_\nu (w_m a_\nu)u(w_m b_\nu t)\in J,
\end{equation}
since both factors in parentheses belong to $R$. For $m=0$ this gives
$J=R$, and for $m>0$ it gives $P_{m-1}\subseteq J$.

Every element of $R$ lies in some $D_m$. If $J$ is nonzero and proper,
choose the least $n$ with $P_n\subseteq J$. For $y\in J\setminus P_n$
we would have $0\ne\pi_n(y)\in J\cap D_n$, because $y-\pi_n(y)\in P_n$.
Applying \eqref{eq:force} at $m=n$ contradicts either properness or
minimality. Thus $J=P_n$.

Now $IJ\subseteq I\cap J$. If $IJ$ is proper, it is completely prime,
so $u^2\in IJ$ for $u\in I\cap J$ implies $u\in IJ$. The case $IJ=R$
is immediate.
\end{proof}

\section{Right ideals in a single extension}\label{sec:step}

We use right modules throughout the proof of Noetherianity, switching
to the opposite rings to obtain the assertion for left modules. In this
section fix $i>0$ and write $K=K_i$, $L=K_{i+1}$, $h=h_i$, $g=g_i$,
$\partial=\partial_i$, $\Delta=\Delta_i$. Keep the fields $L_k$ and
derivatives of Section~\ref{sec:fields} for this block.

For $a<j$ define
\[
 U_{a,a+1}=X_a,\qquad
 U_{a,j+1}=\varphi_j(U_{a,j})=U_{a,j}-c_{a,j}g_j.
\]
The last equality follows inductively from $U_{a,j}-X_a\in K_j$.
Choose one column of the following table. Scalars in opposite rings
are written with the same letters.
\[
\begin{array}{c|cc}
 &\text{ordinary rings}&\text{opposite rings}\\ \hline
 E&D_{i+1}&D_{i+1}^{\mathrm{op}}\\
 B&\varphi_i(D_i)&D_i^{\mathrm{op}}\\
 T&X_i&-X_i^{\mathrm{op}}\\
 c_a&c_{a,i}&-c_{a,i}\\
 Z_a&\varphi_i(X_a)&U_{a,i}^{\mathrm{op}}\\
 Y_a&X_a&U_{a,i+1}^{\mathrm{op}}
\end{array}
\qquad (a<i).
\]
In either column $B$ is generated by $K$ and the $Z_a$. For
$Z=Z_a$, $c=c_a$, $Y=Y_a$, equations \eqref{eq:operators} and
\eqref{eq:move} give
\begin{equation}\label{eq:step-rel}
\begin{gathered}
 \relax[Z,h]=c\in K^\times,\qquad [Z,K]\subseteq K,\qquad
 [Z,f]=c\Delta f\quad(f\in W_i),\\
 [T,f]=\partial f\quad(f\in L),\qquad
 [Z,T]=-cgT,\qquad Y=Z+cg .
\end{gathered}
\end{equation}
In the ordinary ring, replacing $X_a$ by $X_a-cg$ changes the
commutator $-Tcg$ with $T$ to $-cgT$. In the opposite ring put
$c'=c_{a,i}$. Since $X_i$ commutes with $K_i$,
$[U_{a,i},X_i]=-X_i c'g$. Thus
$[Z,T]=[U_{a,i},X_i]^{\mathrm{op}}=-cgT$ with $c=-c'$,
and $U_{a,i+1}^{\mathrm{op}}=Z+cg$.

\begin{proposition}\label{prop:step}
Let $q\in B$ satisfy $(\ast_i)$, using the commutator in the chosen
ring, and let $V$ be a right ideal of $E$ containing $q$. Then
\begin{enumerate}
\item $V=(V\cap B)E$.
\item If $b\in B$, $y\in E$, and $b+yT\in V$, then $y\in V$.
\item If $a<i$, $y\in E$, and $yY_a\in V$, then $y\in V$.
\end{enumerate}
\end{proposition}

We prove the proposition in four steps. The choice $i>0$ ensures that
we can choose an index $a<i$ even when proving the first two parts.

\subsection{Bounding the rows needed to span the ideal}
Let $E_k$ be the additive group of finite sums of $bT^e f$ with
$b\in B$, $e\in\mathbb N_0$, $f\in L_k$. In particular
$E_0=\sum_{e\ge0}BT^e$ since $T$ commutes with $K$. Write
\[
 V_k=(V\cap E_k)L
\]
for the right $L$-span. We first show that $V=V_k$ for some $k$.
Although $E$ is right Noetherian, the $V_k$ need only be modules over
a smaller ring.

Let $\mathcal C$ be the centralizer of $h$ in $E$. Fix $a<i$ and put
$C=c_a^{-1}Z_a$. Then $[C,h]=1$. The derivation $H_h$ is locally
nilpotent on $E$. If $H_h^{d+1}(u)=0$, then $H_h^d(u)\in\mathcal C$,
and subtracting $C^d H_h^d(u)/d!$ from $u$ gives an element killed
by $H_h^d$. The coefficient can also be put on the left. Applying the
highest power of $H_h$ to a putative relation proves uniqueness, hence
\begin{equation}\label{eq:Cexp}
 E=\bigoplus_{d\ge0} C^d\mathcal C
   =\bigoplus_{d\ge0}\mathcal C C^d,\qquad
 [C,\mathcal C]\subseteq\mathcal C .
\end{equation}
The commutator inclusion follows from the Jacobi identity. For a
right ideal $I$ of $\mathcal C$, the second expansion gives
$IE\cap\mathcal C=I$. Thus $\mathcal C$ is right Noetherian by
Lemma~\ref{lem:normal}.

Write $q=\sum_{j=0}^d C^j a_j$ with $a_j\in\mathcal C$ and $a_d\ne0$.
Condition $(\ast_i)$ gives $a_d=H_h^d(q)/d!\in K^\times$.
For $m\ge d$ and $b\in\mathcal C$, the coefficient of $C^m$ in
$q C^{m-d}a_d^{-1}b$ is $b$, with no higher terms by \eqref{eq:Cexp}.
In moving $a_d$ across each $C$, the commutator lies in
$\mathcal C$ and loses one power of $C$. The only term of degree $m$
therefore has coefficient $a_da_d^{-1}b=b$.
Descending reduction shows that $E/qE$ is generated over $\mathcal C$
on the right by the images of $1,C,\ldots,C^{d-1}$. When $d=0$ the
quotient is zero. In all cases it is a Noetherian right
$\mathcal C$-module.

To see that each $V_k$ is stable under $\mathcal C$, we describe its
generators. Let $\mathcal C'$ be the subring generated by $L,T$ and all
$U\in B$ satisfying
\begin{equation}\label{eq:tangent}
 [U,h]=[U,T]=0,\qquad [U,K]\subseteq K,\qquad [U,W_i]=0 .
\end{equation}
Clearly $\mathcal C'\subseteq\mathcal C$. Each $Z_b-c_bC$ for $b<i$
satisfies \eqref{eq:tangent} by \eqref{eq:step-rel}. Also $[C,U]$
satisfies \eqref{eq:tangent} whenever $U$ does. Indeed,
$[C,h]=1$, $[C,T]=-gT$, $[C,W_i]\subseteq W_i$ and $[C,K]\subseteq K$,
so the four assertions follow from the Jacobi identity and $[U,g]=0$.
Since $[C,L]\subseteq L$, we get $[C,\mathcal C']\subseteq\mathcal C'$.
Adjoining $C$ to $\mathcal C'$ gives all the $Z_b$ and hence $E$.
Moving $C$ to one side and using uniqueness in \eqref{eq:Cexp} shows
$\mathcal C'=\mathcal C$.

Now $E_k$ is closed under right multiplication by $T$ since
$fT=Tf-\partial f$ and $\partial L_k\subseteq L_k$. It is also closed
under right multiplication by any $U$ as in \eqref{eq:tangent}, since
$[U,L_k]\subseteq L_k$ and $[U,T]=0$. These right multiplications
therefore preserve $V\cap E_k$. Commuting $T$ or $U$ past the final
scalar in $(V\cap E_k)L$ adds only terms with final scalar in $L$.
Consequently $V_k$ is a right $\mathcal C$-submodule. Since $q\in V\cap B$,
every $qbT^e$ lies in $V\cap E_0$, so \eqref{eq:basis} gives
$qE\subseteq V_0$. The ascending sequence $V_k/qE$ stabilizes in
$E/qE$, and $\bigcup_k V_k=V$. This proves the claimed bound.

\subsection{Removing rows by partial differentiation}
For any $K$-linear map $D\colon L\to L$ put
\[
 D^\#\left(\sum_j b_jT^{e_j}f_j\right)
     =\sum_j b_jT^{e_j}D(f_j).
\]
This is well defined by Lemma~\ref{lem:basis}, since $T$ commutes
with $K$ and one can expand the $f_j$ in a $K$-basis of $L$. If $D$
is a derivation killing $L_k$ and $V=V_k$, then $D^\#V\subseteq V$.
In fact $D^\#(uf)=uD(f)$ for $u\in V\cap E_k$, $f\in L$.

Suppose $V=V_{k+1}$. Fix $\ell$ and put $P=P_{k,\ell}$,
$Q=Q_{k,\ell}$. For $f\in L_{k+1}$ we have $Q([Z,f])=cP(f)$.
Both sides are derivations on this subfield, since $Q$ kills
$L_{k+1}$. They agree on $K$ and on the block generators in this field
by Lemma~\ref{lem:constants} and \eqref{eq:step-rel}. We claim that
\begin{equation}\label{eq:read}
 Q^\#(vZ)=Q^\#(vY)=-(P^\#v)c\qquad(v\in E_{k+1}).
\end{equation}
Indeed, write
\[
 bT^e fZ=bT^e Z f-bT^e[Z,f].
\]
In the first term move $Z$ to the left. The corrections obtained from
$[T,Z]=cgT$ and moving the scalars to the right use only $c$ and
$\partial^j g$, which $Q$ kills along with $f$. The extra summand
$bT^efcg$ for $Y$ is also killed. The second term gives the asserted
value, since $c$ commutes with $T$ and the field $L$. As $Q^\#V\subseteq V$
and $c$ is invertible, this gives
\begin{equation}\label{eq:remove}
\begin{aligned}
 v\in V\cap E_{k+1} &\ \Longrightarrow\ P^\#v\in V,\\
 v\in E_{k+1},\quad vY\in V &\ \Longrightarrow\ P^\#v\in V.
\end{aligned}
\end{equation}

The first implication gives $V=V_k$. To prove it, take
$v=\sum_{j=1}^s b_jT^{e_j}f_j\in V\cap E_{k+1}$ and induct on the
number $s$ of terms, the empty sum being clear. Omit zero terms.
Multiply on the right by the inverse of one of the field coefficients
to normalize it to $1$. This preserves membership in $V$ and can be
undone in the $L$-space $V_k$. If all coefficients now lie in $L_k$,
we are done. Otherwise choose $P$ and an index $j$ with $P(f_j)\ne0$
by Lemma~\ref{lem:constants}. With $v$ denoting the normalized sum,
both
\[
 P^\#v,\qquad v-(P^\#v)P(f_j)^{-1}f_j
\]
belong to $V\cap E_{k+1}$ and have expressions with fewer terms.
Here the partial derivative preserves $L_{k+1}$, so both expressions
are eligible for the same induction.
The first loses the normalized term and the second loses the $j$th
term. Induction puts both in $V_k$, hence $v\in V_k$. Taking the
$L$-span proves $V=V_k$. Starting at the bound just proved and repeating
gives
\begin{equation}\label{eq:vzero}
 V=(V\cap E_0)L .
\end{equation}

For the second implication in \eqref{eq:remove}, let $yY\in V$ and
choose a field $L_{k+1}$ containing all the final coefficients of $y$.
By \eqref{eq:vzero}, $V=V_{k+1}$ at every level. If some $f_j$ lies
outside $L_k$, choose $P$ with $P(f_j)\ne0$ and subtract
$(P^\#y)P(f_j)^{-1}f_j\in V$ from $y$. This removes a term and
preserves the condition that the product on the right by $Y$ lies in
$V$. Here we keep the original scale of $y$, as $Y$ need not commute
with a normalizing scalar. Reducing the number of terms and then the
field index gives
\begin{equation}\label{eq:reduceY}
 y\equiv v\pmod V,\qquad v\in E_0,\qquad vY\in V .
\end{equation}

\subsection{Separating the powers of the operator}
For $v=\sum_{j=0}^e b_jT^j\in E_0$ let $J_e$ be the partial derivative
with respect to $G^{(i)}_{0,e+1}$. If $e>0$ then
\begin{equation}\label{eq:highest}
 J_e^\#(vZ)=J_e^\#(vY)=(-1)^e b_e c .
\end{equation}
To see this, expand
\[
 T^eZ=ZT^e+\sum_{r=0}^{e-1}T^r c g T^{e-r},\qquad
 gT^s=\sum_{j=0}^s(-1)^j\binom{s}{j}T^{s-j}\partial^j g .
\]
In the summand indexed by $r$, differentiating $g$ at most $e-r$
times is possible. Terms of $v$ of degree below $e$ therefore
cannot contribute a derivative of order $e$.
The only final coefficient involving $\partial^e g=G^{(i)}_{0,e+1}$
comes from $r=0$ and $j=e$. The term $T^e(Y-Z)=T^ecg$ contributes
nothing. For $e=0$ we have instead $J_0^\#(vY)=b_0c$.

Equation~\eqref{eq:vzero} implies $J_e^\#V\subseteq V$ for every $e$.
If $v\in V\cap E_0$ has positive degree, then $vZ\in V$, and
\eqref{eq:highest} yields $b_e\in V$. Subtract $b_eT^e$ and repeat.
At degree zero $v=b_0$ already lies in $V$. Hence
\begin{equation}\label{eq:extended}
 V=\sum_{e\ge0}(V\cap B)T^e L=(V\cap B)E ,
\end{equation}
which proves part~(1). For $v$ as in \eqref{eq:reduceY} use $vY\in V$
at each stage of the same reduction. The formula for $J_0^\#(vY)$
handles degree zero as well. Thus $v\in V$ and $y\in V$, proving part~(3).

\subsection{Separation from the constant term}
Use a basis $\mathcal U$ in \eqref{eq:basis} containing $1$.
By \eqref{eq:extended}, an element lies in $V$ precisely when each of
its $B$-coefficients in this basis lies in $V\cap B$. Indeed, expanding
the final scalars over $K$ preserves this condition since $V\cap B$
is a right ideal of $B$. If $y\ne0$ has largest $T$-exponent $e$, the
coefficients of exponent $e+1$ in $b+yT$ are exactly the coefficients
of exponent $e$ in $y$. All corrections from $fT=Tf-\partial f$ have
lower degree. Thus $b+yT\in V$ puts the highest part of $y$ in $V$.
Subtracting this part from $y$ preserves the hypothesis and decreases
the degree. This proves part~(2) and completes the proof of
Proposition~\ref{prop:step}.\hfill$\square$

\section{Increasing sequences of right ideals}\label{sec:sequences}

\subsection{Transport along the tower}
We retain the choice of column from Section~\ref{sec:step}. For each
$j\ge0$ use the following notation, where $d\in B_j$, $z\in A_{j+1}$
and $a<j$.
\[
\begin{array}{c|cc}
 &\text{ordinary rings}&\text{opposite rings}\\ \hline
 A_j&S_j&S_j^{\mathrm{op}}\\
 B_j&D_j&D_j^{\mathrm{op}}\\
 x_j&X_j&X_j^{\mathrm{op}}\\
 \lambda_j(z)&x_j z&z x_j\\
 \mu_j(d+\lambda_j(z))&\varphi_j(d)+z x_j&d+z x_j\\
 \chi_{a,j}&X_a&U_{a,j}^{\mathrm{op}}
\end{array}
\]
In both columns $A_j=B_j\oplus\lambda_j(A_{j+1})$ additively, and
$\mu_j\colon A_j\to A_{j+1}$ is an injective ring homomorphism. In
the ordinary rings this follows by cancellation from the identity
$yx_j=x_j\mu_j(y)$, and in the opposite rings $\mu_j$ is inclusion.
The following identities hold on both sides.
\begin{equation}\label{eq:mu}
\begin{aligned}
 y\lambda_j(t)&=\lambda_j(\mu_j(y)t),&
 \mu_j(\lambda_j(z))&=zx_j,\\
 \chi_{a,a+1}&=x_a,&
 \lambda_j(z)\chi_{a,j}&=\lambda_j(z\chi_{a,j+1}).
\end{aligned}
\end{equation}
For the last identity in the opposite ring use
$U_{a,j}X_j=X_jU_{a,j+1}$ in the ordinary ring.

Fix $n>0$ and $p\in B_n$ satisfying $(\ast_s)$ for all $s\ge n$.
Set $q_n=p$ and $q_{j+1}=\mu_j(q_j)\in B_{j+1}$. By
Lemma~\ref{lem:transport}, or inclusion in the opposite rings, $q_j$
satisfies $(\ast_s)$ for every $s\ge j$, and $q_{j+1}$ also satisfies
$(\ast_j)$.

For a right ideal $V_n$ of $A_n$ containing $p$, define recursively
\begin{equation}\label{eq:Vnext}
 V_{j+1}=\{z\in A_{j+1}\mid \lambda_j(zt)\in V_j
                         \text{ for every }t\in A_{j+1}\}.
\end{equation}
The quantifier over all $t$ makes $V_{j+1}$ a right ideal of $A_{j+1}$,
since $\lambda_j((zu)t)=\lambda_j(z(ut))$. By \eqref{eq:mu} and then
by taking $t=1$,
\begin{equation}\label{eq:Vincl}
 \mu_j(V_j)\subseteq V_{j+1},\qquad
 \lambda_j(V_{j+1})\subseteq V_j,\qquad q_j\in V_j.
\end{equation}
In particular Proposition~\ref{prop:step} applies at $i=j$ to
\[
 E=B_{j+1},\quad B=\mu_j(B_j),\quad q=q_{j+1},\quad
 V=V_{j+1}\cap B_{j+1}.
\]
Here $Y_a=\chi_{a,j+1}$ for $a<j$. In part~(2) we can use $x_j$ in
place of $T$ by replacing $y$ by $-y$ in the opposite rings.

\subsection{Splitting membership into successive coefficients}

\begin{lemma}\label{lem:split}
For $j\ge n$, $d\in B_j$ and $z\in A_{j+1}$,
\begin{equation}\label{eq:split}
 d+\lambda_j(z)\in V_j
 \quad\Longleftrightarrow\quad
 d\in V_j\ \text{ and }\ z\in V_{j+1}.
\end{equation}
For $b\in\mu_j(B_j)$ and $y\in A_{j+1}$ one also has
\begin{align}
 b+yx_j\in V_{j+1}&\ \Longrightarrow\ y\in V_{j+1},\label{eq:cancelx}\\
 y\chi_{a,j+1}\in V_{j+1}&\ \Longrightarrow\ y\in V_{j+1}
 \qquad(a<j).\label{eq:cancelchi}
\end{align}
\end{lemma}
\begin{proof}
Say that the elements of $B_j$ have depth at most $0$ in $A_j$,
and that $d+\lambda_j(z)$ has depth at most $m+1$ if $z$ has depth at
most $m$ in $A_{j+1}$. Every element has finite depth by
\eqref{eq:tower}. Right multiplication by $\chi_{a,j}$ preserves
each depth bound by \eqref{eq:mu}, starting with $\chi_{a,j}\in B_j$.
We induct simultaneously for all $j\ge n$ on the depth bound for the
left side element of \eqref{eq:split} and for $y$ in
\eqref{eq:cancelx} and \eqref{eq:cancelchi}.

At depth zero \eqref{eq:split} is immediate and the remaining
implications are parts~(2) and~(3) of Proposition~\ref{prop:step}.
Suppose all assertions hold through depth $m$. Given
$d+\lambda_j(z)\in V_j$ of depth at most $m+1$, applying $\mu_j$ gives
$\mu_j(d)+zx_j\in V_{j+1}$. By \eqref{eq:cancelx} at depth $m$,
$z\in V_{j+1}$, whence $d\in V_j$ by \eqref{eq:Vincl}. The converse
also follows from \eqref{eq:Vincl}. Thus splitting at depth $m+1$ uses only cancellation at depth $m$.
This proves \eqref{eq:split} at the new bound for all $j$.

Now write $y=e+\lambda_{j+1}(u)$ with $e\in B_{j+1}$ and $u$ of depth
at most $m$. For \eqref{eq:cancelx} the expression in the hypothesis is
\[
 (b+ex_j)+\lambda_{j+1}(u\chi_{j,j+2}).
\]
By the splitting just proved, $b+ex_j\in V_{j+1}$ and
$u\chi_{j,j+2}\in V_{j+2}$. Apply Proposition~\ref{prop:step}(2) to
the first term and \eqref{eq:cancelchi} at depth $m$ to the second.
Thus $e\in V_{j+1}$ and $u\in V_{j+2}$, giving $y\in V_{j+1}$.
For \eqref{eq:cancelchi}, split
\[
 e\chi_{a,j+1}+\lambda_{j+1}(u\chi_{a,j+2})
\]
in the same way. Proposition~\ref{prop:step}(3) gives $e\in V_{j+1}$,
and \eqref{eq:cancelchi} at depth $m$ gives $u\in V_{j+2}$. This
completes the induction.
\end{proof}

\subsection{An order embedding}
Write $\mu_{s,j}=\mu_{j-1}\circ\cdots\circ\mu_s$ for $s<j$, and
$\mu_{j,j}=\mathrm{id}$. Let $\mathcal I_r(B)$ denote the poset of
right ideals of a ring $B$.

\begin{proposition}\label{prop:sequence}
For $n,p$ as above, the assignment
\[
 V_n\longmapsto (F_j(V_n))_{j\ge n},\qquad
 F_j(V_n)=\{b\in B_n\mid\mu_{n,j}(b)\in V_j\},
\]
induces an order embedding of the submodule lattice of $A_n/pA_n$
into $\mathcal F(\mathcal I_r(B_n))$. In particular $A_n/pA_n$ is
Noetherian as a right $A_n$-module.
\end{proposition}
\begin{proof}
The $F_j(V_n)$ are right ideals of $B_n$, increasing by
\eqref{eq:Vincl}, and are monotone in $V_n$ by \eqref{eq:Vnext}.
Suppose $F_j(V_n)\subseteq F_j(W_n)$ for all $j\ge n$, where $W_n$
also contains $p$. Fix $j$. For $n\le s\le j$ form the right ideals
\[
 I_s=\{b\in B_s\mid\mu_{s,j}(b)\in V_j\},\qquad
 J_s=\{b\in B_s\mid\mu_{s,j}(b)\in W_j\}.
\]
Both contain $q_s$. We know $I_n\subseteq J_n$. If $s<j$ and
$I_s\subseteq J_s$, the intersections of $I_{s+1}$ and $J_{s+1}$
with $\mu_s(B_s)$ are $\mu_s(I_s)$ and $\mu_s(J_s)$. By
Proposition~\ref{prop:step}(1) the ideals are generated by these
intersections in $B_{s+1}$. Hence $I_{s+1}\subseteq J_{s+1}$.
This proves $V_j\cap B_j\subseteq W_j\cap B_j$ for all $j$.
Applying \eqref{eq:split} through the finite depth of each element
gives $V_n\subseteq W_n$. The submodules in question correspond to
the right ideals containing $p$. The target satisfies ACC by
Lemma~\ref{lem:normal} and the diagonal argument of
Section~\ref{sec:finite}.
\end{proof}

\section{Descending the remaining finite number of stages}\label{sec:descent}

\subsection{Elements killed by the new operator}
Fix $i\ge0$, put $T=A_{i+1}$ and $x=x_i$. In this section $T$ denotes
a ring. We use a different coefficient subring $B$ from the one in
Proposition~\ref{prop:step}. In the notation of
Section~\ref{sec:sequences} the choices are
\[
\begin{array}{c|cc}
 &\text{ordinary rings}&\text{opposite rings}\\ \hline
 B&D_i&\varphi_i(D_i)^{\mathrm{op}}\\
 S=B+xT&S_i&(\varphi_i(D_i)+S_{i+1}X_i)^{\mathrm{op}} .
\end{array}
\]
In either case $Bx\subseteq xB_{i+1}$ by \eqref{eq:move}, so $S$ is
a subring of $T$.

\begin{lemma}\label{lem:xkernel}
The right $T$-module $T/xT$ is Noetherian. For any right ideal $V$ of
$T$ containing $x$,
\begin{equation}\label{eq:xkernel}
 y\in T,\quad yx\in V
 \quad\Longrightarrow\quad y\in B+V.
\end{equation}
\end{lemma}
\begin{proof}
Take $n=i+1$ and $p=x$. Lemma~\ref{lem:detect} gives all the required
conditions for Lemma~\ref{lem:split} and
Proposition~\ref{prop:sequence}, proving Noetherianity of the quotient.
With $V_n=V$, write $y=e+\lambda_n(z)$, $e\in B_n$. Then
\[
 yx=ex+\lambda_n(z\chi_{i,n+1})\in V.
\]
Equations \eqref{eq:split} and \eqref{eq:cancelchi} imply $ex\in V$
and $z\in V_{n+1}$. Thus $y\equiv e\pmod V$.

Apply Lemma~\ref{lem:basis} to $B\subseteq B_{i+1}$ with the operator
$T'=x$ in the ordinary ring and $T'=-x$ in the opposite ring. Every
term with positive $T'$-exponent lies in $xT\subseteq V$, since
$BT'\subseteq T'B_{i+1}$. Hence $y$ is congruent modulo $V$ to a sum
$u=\sum_j b_j f_j$ with $b_j\in B$, $f_j\in K_{i+1}$. We have
$uT'\in V$, so $f_jT'=T'f_j-\partial_i f_j$ gives
$\sum_j b_j\partial_i f_j\in V$. If some $f_j\notin K_i$, then
$\partial_i f_j\ne0$ by Lemma~\ref{lem:constants}. Subtract from $u$
the latter sum multiplied on the right by $(\partial_i f_j)^{-1}f_j$.
The new representative has fewer terms and still has product with
$T'$ in $V$. Iteration leaves a representative in $B$, since
$K_i\subseteq B$.
\end{proof}

\subsection{Restriction of scalars}

\begin{lemma}\label{lem:restrict}
Let $B\subseteq S\subseteq T$ be unital subrings with the same
identity, $B$ right Noetherian, $x\in T$, $xT\subseteq S$ and
$Bx\subseteq xT$. Assume \eqref{eq:xkernel} for every right ideal
$V$ of $T$ containing $x$. Every Noetherian right $T$-module $N$ is
Noetherian upon restriction to $S$.
\end{lemma}
\begin{proof}
For a right $T$-module $M$ put $H(M)=\{z\in M\mid zx=0\}$, a right
$B$-module since $Bx\subseteq xT$. If $0\ne v\in H(M)$, then
\begin{equation}\label{eq:H}
 H(M)\cap vT=vB,\qquad H(M)/vB\ \hookrightarrow\ H(M/vT).
\end{equation}
Indeed, if $vt\in H(M)$ then the right annihilator of $v$ contains
$x$ and $tx$. Equation~\eqref{eq:xkernel} gives $vt=vb$ for some
$b\in B$. The reverse inclusion is immediate and the embedding is
induced by the quotient map.

Starting at $M=N$, pass to $M/vT$ whenever $H(M)\ne0$ by choosing
such a $v$. Each step strictly enlarges the kernel of the map from $N$
to the current quotient, so ACC over $T$ makes this process finite.
Since $vB$ is a cyclic module over the right Noetherian ring $B$,
\eqref{eq:H} proves by backward induction that $H(N)$ is Noetherian
over $B$. The same applies to every $T$-quotient of $N$.

For a right $S$-submodule $Y$ of $N$ let
\[
 C(Y)=\{z\in N\mid zT\subseteq Y\},
\]
the largest $T$-submodule contained in $Y$. Along an increasing
sequence of such $Y$ these $C(Y)$ stabilize, say at $C$. Thereafter
$Y/C\subseteq H(N/C)$ since $YxT\subseteq Y$. Thus the sequence
stabilizes by the ACC for $B$-submodules of $H(N/C)$.
\end{proof}

\subsection{Descent of cyclic quotients}
Return to the specific rings at the beginning of this section.

\begin{proposition}\label{prop:descent}
If $p\in A_i$ and $T/pT$ is Noetherian over $T=A_{i+1}$ on the right,
then $A_i/pA_i$ is Noetherian over $A_i$ on the right.
\end{proposition}
\begin{proof}
In the ordinary rings $S=A_i$. By Lemmas~\ref{lem:xkernel} and
\ref{lem:restrict}, $T/pT$ and $T/xT$ remain Noetherian over $S$.
The module $pT/pS$ is an image of $T/S$ by multiplication on the left
by $p$, and $T/S$ is an image of $T/xT$. The exact sequence of right
$S$-modules
\[
 0\longrightarrow pT/pS\longrightarrow T/pS
 \longrightarrow T/pT\longrightarrow0
\]
gives the result for the submodule $S/pS$ of $T/pS$.

In the opposite rings $A_i=B_i+Tx$, whereas $S=B+xT$. There is a
ring isomorphism $\rho\colon A_i\to S$ determined by
\[
 xd=\rho(d)x,\qquad
 \rho(a^{\mathrm{op}}+tx)=\varphi_i(a)^{\mathrm{op}}+xt
 \quad(a\in D_i,\ t\in T).
\]
Indeed, \eqref{eq:move} gives the displayed identity. Cancellation
proves multiplicativity and injectivity, and the formula shows
surjectivity. Restrict $T/pT$ to $S$ by Lemma~\ref{lem:restrict} and
transfer this action via $\rho$ to $A_i$. Then
\[
 T/pT\longrightarrow A_i/pA_i,\qquad t+pT\longmapsto tx+pA_i
\]
is well defined since $pTx\subseteq pA_i$, and right $A_i$-linear
since $xd=\rho(d)x$. Indeed, the image is $(Tx+pA_i)/pA_i$ and
$(tx)d=t\rho(d)x$. Its cokernel is a quotient of $A_i/Tx\simeq B_i$.
Here $Tx$ is a two-sided ideal of $A_i$ by the decomposition of $S_i$
in Section~\ref{sec:ideals}. The cokernel is therefore Noetherian,
as is the image, giving the assertion.
\end{proof}

\begin{corollary}\label{cor:noeth}
The ring $R$ is left and right Noetherian.
\end{corollary}
\begin{proof}
For $0\ne p\in A_0$ choose $m$ with $p\in B_m$. At $n=m+1$,
Lemma~\ref{lem:detect} and Proposition~\ref{prop:sequence} give the
Noetherian right module $A_n/pA_n$. Since $p$ lies in every $A_i$,
$n$ applications of Proposition~\ref{prop:descent} give the same
assertion at $A_0$. An ascending chain of right ideals of $A_0$
which reaches a nonzero term stabilizes by passing to $A_0/pA_0$
for any nonzero $p$ in that term. Apply this in both columns.
\end{proof}

\section{Primitive ideals}\label{sec:primitive}

A left primitive ideal is the annihilator of a simple left module.
We use the analogous convention for right primitive ideals. Two
elementary observations distinguish the zero ideal from the $P_n$.

\begin{lemma}\label{lem:retract}
Suppose $B$ is left Noetherian and $\pi_n$ are unital endomorphisms
of $B$ such that each element is fixed by all sufficiently late $\pi_n$.
Every simple left $B$-module is annihilated by some $\ker\pi_n$.
\end{lemma}
\begin{proof}
For a nonzero element $m$ of a simple left module $M$, the left ideal
$L=\{b\in B\mid bm=0\}$ is maximal since $Bm=M$. Choose $\pi_n$ fixing
all elements in a finite generating set of $L$. Then
$L\subseteq\pi_n^{-1}(L)\subsetneq B$, the strict inclusion following
from $\pi_n(1)=1$. By maximality $\pi_n^{-1}(L)=L$, so $\ker\pi_n$
lies in $L$. This kernel is two-sided and thus annihilates $Bm$.
\end{proof}

\begin{lemma}\label{lem:adjacent}
Let $J\subsetneq K$ be ideals of a left Noetherian ring $B$ with
$K^2=K$, and suppose every ideal properly containing $J$ contains $K$.
Then $J$ is left primitive.
\end{lemma}
\begin{proof}
Since $B$ is left Noetherian, we may choose a left ideal $L$ maximal
subject to $J\subseteq L\subsetneq K$. Then $M=K/L$ is simple.
Since $JK\subseteq J\subseteq L$, we have $JM=0$ and hence
\[
                  J\subseteq\operatorname{Ann}_B(M).
\]
Suppose that $J\subsetneq\operatorname{Ann}_B(M)$. The annihilator
is a two-sided ideal, so the hypothesis gives
$K\subseteq\operatorname{Ann}_B(M)$. Thus $K$ annihilates $K/L$,
which implies $K=K^2\subseteq L$, contradicting $L\subsetneq K$.
It follows that $\operatorname{Ann}_B(M)=J$.
\end{proof}

The endomorphisms in \eqref{eq:truncation} fix every element of $R$
eventually and have nonzero kernels. Corollary~\ref{cor:noeth} and
Lemma~\ref{lem:retract} therefore exclude a faithful simple module
on either side, applying the lemma also to $R^{\mathrm{op}}$.
For $J=P_n$ take $K=R$ when $n=0$ and $K=P_{n-1}$ otherwise.
Proposition~\ref{prop:ideals} supplies the hypotheses of
Lemma~\ref{lem:adjacent} on both sides. Thus each $P_n$ is left and
right primitive, as is the zero ideal in each quotient $R/P_n$.
The Jacobson radical is $\bigcap_nP_n=0$, and every prime is an
intersection of primitive ideals. This proves part~(2) of
Theorem~\ref{thm:main}.

\subsection{Primitivity and passage to a factor ring}

\begin{corollary}\label{cor:ts}
The ring $R$ is right Noetherian and fully prime, but it is neither
left nor right primitive. For every nonzero proper ideal $I$, the
factor ring $R/I$ is primitive on both sides.
\end{corollary}
\begin{proof}
Corollary~\ref{cor:noeth} gives right Noetherianity, and
Proposition~\ref{prop:ideals} and \eqref{eq:truncation} show that
every proper ideal is completely prime. The primitive ideals on
either side are exactly the $P_n$. These exhaust the nonzero proper
ideals and exclude $0$.
\end{proof}

Tsutsui's conference report \cite[p.~87]{Ts} asserts that every
factor ring of a right Noetherian fully prime ring is primitive.
Among the nonzero factor rings of our example, $R/0$ is the unique
exception. To explain why the choice of quotient matters, we compute
the set used in the proof sketch on p.~88.

Let $S(B)$ denote the set of prime ideals of a ring $B$.
A right $B$-module $X$ is \emph{$S(B)$-injective} if every right
$B$-linear map from a member of $S(B)$ to $X$ extends to $B$.
Following \cite[p.~88]{Ts}, write $G(A)$ for the set of ideals $J$
of a ring $A$ such that, for $B=A/J$, some $S(B)$-injective right
$B$-module is not injective. For our ring,
\begin{equation}\label{eq:G}
 G(R)=\{0\}\cup\{P_n\mid n\ge1\},\qquad \max G(R)=P_1.
\end{equation}

To prove \eqref{eq:G}, take $J=0$ or $J=P_n$ with $n\ge1$. Put
$B=R/J$, $M=P_0/J$ and $X=B/M$. Then $B$ is a domain and $M\ne0$.
By Proposition~\ref{prop:ideals}, each proper ideal $I$ of $B$
lies in $M$ and satisfies $I^2=I$. Thus every right $B$-linear map
$f\colon I\to X$ satisfies
\[
 f(I)=f(I^2)=f(I)I=0.
\]
Hence $X$ is $S(B)$-injective. Now choose $0\ne a\in M$ as in
\cite[p.~88]{Ts}. Since $B$ is a domain, $ab\mapsto b+M$ defines
a right $B$-linear map $aB\to X$ taking $a$ to $1+M\ne0$.
Every map $B\to X$ of right $B$-modules sends $a$ to zero because
$Xa=0$. Thus $X$ is not injective. This leaves only $J=P_0$ and
$J=R$, which give a field and the zero ring, respectively. All
unital modules over either ring are injective.

The proof sketch in \cite[p.~88]{Ts} chooses a maximal member $J$
of $G(R)$ and then assumes that $J=0$. Since $(R/J)/(I/J)\simeq R/I$,
\[
   G(R/J)=\{I/J\mid I\in G(R),\ J\subseteq I\}.
\]
By \eqref{eq:G} the only choice is $J=P_1$, so $G(R/P_1)=\{0\}$.
Yet $R/P_1$ is primitive on both sides by Corollary~\ref{cor:ts}.
Thus the nonprimitivity of $R$ does not survive passage to this quotient.

The existential quantifier on p.~88 is essential. Requiring every
$S(B)$-injective module to be noninjective would make $G(A)$ empty,
since the zero module is injective.

The stronger hypothesis in \cite{TsL} that every left ideal be
idempotent fails here. For $0\ne a\in P_0$, we have $Ra\subseteq P_0$, so
\[
 (Ra)^2\subseteq P_0a\subsetneq Ra,
\]
where $a\notin P_0a$ by right cancellation.

\section{Left and right module Krull dimensions}\label{sec:dim}

\subsection{Deviation and bounds}
We use the deviation formulation of module Krull dimension
\cite{GR}. A singleton has deviation $-1$, below every ordinal.
More generally, we assign this value to any poset with no two
distinct comparable elements. For an ordinal $\alpha$, define
$\operatorname{dev} L\le\alpha$ recursively as follows. In every
nonincreasing sequence $u_0\ge u_1\ge\cdots$ in $L$, all but finitely
many intervals $[u_{j+1},u_j]$ must be singletons or have deviation
at most some ordinal $\beta_j<\alpha$. If $L$ has two distinct
comparable elements, its deviation, when defined, is the least ordinal
giving such a bound. Write
$\operatorname{Kdim} M$ for the deviation of the submodule lattice
of $M$, specifying the scalar ring by a subscript when necessary.
Thus $\operatorname{Kdim}0=-1$. The submodule lattice of $V/U$ is
order isomorphic to the interval $[U,V]$.

\begin{lemma}\label{lem:dev}
A map preserving strict order pulls back any deviation bound.
A common deviation bound for finitely many posets is a bound for
their product. In particular if $U\subseteq M$ is a submodule and
$U$ and $M/U$ have a common module Krull dimension bound, then $M$
has that bound as well.
\end{lemma}
\begin{proof}
For the first assertion, take the image of a descending sequence.
A singleton image interval forces equal consecutive arguments.
For any other interval admitting a smaller bound, the restricted map
to that interval still preserves strict order, so transfinite induction
applies. For products, project a descending sequence to each factor.
Outside a finite union of exceptional sets, all nonsingleton
coordinate intervals have bounds whose maximum is less than the
original ordinal. Apply induction to the product of these intervals.
If every coordinate interval is a singleton the claim is immediate.

For the last assertion use the map
\[
 V\longmapsto \big(V\cap U,(V+U)/U\big).
\]
It preserves strict inclusions. Indeed, if $V\subseteq W$ and their
images agree, write $w\in W$ as $v+u$ with $v\in V$ and $u\in U$.
Then $u\in W\cap U=V\cap U$, giving $w\in V$.
\end{proof}

In particular, subquotients inherit bounds, as do modules obtained
by finite extensions of modules with a common bound. If the action of
a larger ring extends a smaller ring action, the submodule lattice for
the larger ring is a subposet of that for the smaller one.

\subsection{The lower bound on both sides}\label{sec:lower}

An infinite strictly descending chain of prime ideals in a Noetherian
ring $B$ forces both module Krull dimensions to be at least $\omega$.
Indeed, finite segments of the chain give arbitrarily large finite
lower bounds for the classical Krull dimension, and
\[
 \operatorname{Cl.K.dim}(B)\leq \operatorname{Kdim}(B_B)
\]
by \cite[Exercise~15F]{GW} and \cite[Lemma~5.3.2]{Woodward}.
Apply the same inequality to $B^{\mathrm{op}}$ for the left side.

For our ring, complete primeness also gives a direct proof of the
lower bound. We include it to exhibit the relevant intervals in the
one-sided ideal lattices.
Let $J\subsetneq I$ be ideals of a ring $B$ with $J$ completely prime.
Choose $c\in I\setminus J$. In the left ideal lattice above $J$ consider
the descending sequence $J+Bc^m$ for $m\ge0$. For every $m$ the map
\[
 U\longmapsto J+Uc^m
\]
embeds the interval of left ideals $I\subseteq U\subseteq B$ into
$[J+Bc^{m+1},J+Bc^m]$. Indeed $Bc\subseteq I$, and if
$uc^m\in J+Vc^m$, then $(u-v)c^m\in J$ for some $v\in V$, so $u-v\in J$
by complete primeness. This proves order reflection for $V\supseteq I$.
Thus a bound $\alpha\ge0$ on the left module dimension of $B/J$ gives
a bound strictly below $\alpha$ on that of $B/I$, by the definition
of deviation and Lemma~\ref{lem:dev}. The opposite ring gives the
same conclusion on the right.

Now apply this argument successively to
$P_{n+1}\subsetneq P_n$. Since $R/P_0\ne0$, induction shows that
the module Krull dimension of $R/P_n$ is at least $n$ on each side.
Each $R/P_n$ is a quotient of the corresponding regular module, so
neither regular module can have finite Krull dimension.

\subsection{Increasing sequences and finite stages}

\begin{lemma}\label{lem:flagdim}
If $L$ satisfies ACC and $\operatorname{dev}L\le\alpha$ for an ordinal
$\alpha$, then $\operatorname{dev}\mathcal F(L)\le\alpha+1$.
\end{lemma}
\begin{proof}
Each $f\in\mathcal F(L)$ is eventually constant, with eventual value
$e(f)$. For a descending sequence $f_0\ge f_1\ge\cdots$ the $e(f_j)$
are nonincreasing. For all but finitely many $j$ the interval
$C_j=[e(f_{j+1}),e(f_j)]$ is a singleton or has deviation bounded by
$\beta_j<\alpha$. Fix such a $j$ and take $N$ so that both endpoint
sequences have stabilized from index $N$. Splitting off the first
$N$ coordinates embeds the interval $[f_{j+1},f_j]$ into
\[
 L^N\times\mathcal F(C_j).
\]
The cutoff $N$ may depend on $j$. No common cutoff for the whole
descending sequence is needed.
The second factor is a singleton if $C_j$ is. Otherwise $C_j$ satisfies
ACC and transfinite induction bounds the second factor by
$\beta_j+1\le\alpha$. Lemma~\ref{lem:dev} now bounds the displayed
interval by $\alpha$, as required.
\end{proof}

The right and left ideal lattices of a field have deviation zero.
The leading coefficient maps in Lemma~\ref{lem:normal} preserve strict
inclusion, so Lemmas~\ref{lem:dev} and \ref{lem:flagdim} bound both
regular module dimensions of $D_n$ by $n$. This also bounds the
dimensions for copies of $D_n$ under $\varphi_n$ and for the opposite
rings. Under the hypotheses of Proposition~\ref{prop:sequence}, its
order embedding therefore gives
\begin{equation}\label{eq:cyclebound}
 \operatorname{Kdim}_{A_n}(A_n/pA_n)\le n+1.
\end{equation}

\subsection{A dimension bound for restriction of scalars}

\begin{lemma}\label{lem:dimrestriction}
Under the hypotheses of Lemma~\ref{lem:restrict}, suppose
$\operatorname{Kdim}(B_B)\le b$ and $\operatorname{Kdim}_T N\le k$
with $b,k\in\mathbb N_0$, where $N$ is a Noetherian right $T$-module.
Then
\[
 \operatorname{Kdim}_S N\le b+k+1.
\]
\end{lemma}
\begin{proof}
For every $T$-quotient $M$ of $N$, the finite process in
\eqref{eq:H} bounds $\operatorname{Kdim}_B H(M)$ by $b$. In fact at
each step $vB$ is a quotient of $B_B$, and the remaining quotient of
$H(M)$ embeds into the next kernel. Apply Lemma~\ref{lem:dev}
backwards along these steps.

Induct on $k$. Take a descending sequence $Y_j$ of right $S$-submodules
of $N$ and put $C_j=C(Y_j)$ as in Lemma~\ref{lem:restrict}. The $C_j$
form a descending sequence of $T$-submodules. Since
$C_{j+1}\subseteq Y_{j+1}\cap C_j$, we have the exact sequence of
right $S$-modules
\[
 0\longrightarrow C_j/(Y_{j+1}\cap C_j)
 \longrightarrow Y_j/Y_{j+1}
 \longrightarrow Y_j/(Y_{j+1}+C_j)\longrightarrow0 .
\]
The maps are induced by inclusion and projection. The kernel of the
projection is $(C_j+Y_{j+1})/Y_{j+1}$, giving the indicated left term.
The right-hand term is a quotient of $Y_j/C_j$, a $B$-submodule
of $H(N/C_j)$. Its dimension over $B$, hence also over $S$, is at
most $b$. The left-hand term is a quotient of the
restriction of $C_j/C_{j+1}$. When $k=0$, this factor is eventually
zero. When $k>0$, all but finitely many $C_j/C_{j+1}$ have $T$-dimension
at most $k-1$ and are Noetherian over $T$. Induction bounds their
restrictions by $b+k$. Thus, in either case, Lemma~\ref{lem:dev}
bounds all but finitely many middle terms by $b+k$. This proves the
claim.
\end{proof}

\subsection{Completion of the dimension calculation}
For any $0\ne p\in A_0$ take $n$ as in Corollary~\ref{cor:noeth}.
By \eqref{eq:cyclebound} the initial quotient $A_n/pA_n$ has finite
module dimension. At a descent from $i+1$ to $i$, the quotient
$T/xT$ of Lemma~\ref{lem:xkernel} also has finite dimension by
\eqref{eq:cyclebound} applied with $n=i+1$ and $p=x$. The coefficient
rings $B$ and $B_i$ used in Proposition~\ref{prop:descent} have regular
module dimensions at most $i$. Lemma~\ref{lem:dimrestriction} therefore
keeps both restricted quotients finite in dimension. In the ordinary
rings the subquotients and exact sequence in
Proposition~\ref{prop:descent} give a finite bound at $A_i$. In the
opposite rings transfer via $\rho$ preserves the submodule lattice,
and the remaining cokernel is a quotient of the regular module of $B_i$,
with action through $A_i\to B_i$. The same finite bound conclusion
follows by Lemma~\ref{lem:dev}. We conclude that $A_0/pA_0$ has finite
module dimension for every $0\ne p\in A_0$. Every proper quotient of
the regular module is an image of such a cyclic quotient. More explicitly, starting with $k_n=n+1$
one can use $k_i=i+1+\max\{k_{i+1},i+2\}$ at each earlier stage.
Indeed $i+2$ bounds the dimension of $T/xT$ before restriction,
and the extra cokernel in the opposite case has dimension at most $i$.

Finally take a descending sequence $I_0\supseteq I_1\supseteq\cdots$
of right ideals of $A_0$. Whenever $I_{j+1}\ne0$, choose
$0\ne p\in I_{j+1}$. Then $I_j/I_{j+1}$ is a subquotient of
$A_0/pA_0$, and so has finite dimension. There is at most one transition
from a nonzero term to zero. This gives the bound $\omega$ for each
regular module by applying the argument in both columns. The lower bound in
Section~\ref{sec:lower} gives equality on both sides and completes
the proof of Theorem~\ref{thm:main}.\hfill$\square$

\paragraph{Scope of formal verification.}
The theorem \href{https://github.com/metalica-program/NoetherianRings/blob/0b46b607845b74d61b0feba5cb01bc6e479e0425/Supplement.lean\#L400}{\texttt{RingResearch.paperTwo}}
in \texttt{Supplement.lean} exhibits a Noetherian $\mathbb Q$-algebra
and a sequence of ideals as in Theorem~\ref{thm:main}. It includes
the isomorphism $R/P_0\simeq\mathbb Q$, both primitive
spectra and the dimension bounds for proper quotients of the regular
modules. Right modules are represented by left modules over the
opposite ring.

Lemma~\ref{lem:adjacent} is proved in \href{https://github.com/metalica-program/NoetherianRings/blob/0b46b607845b74d61b0feba5cb01bc6e479e0425/RingResearch/ACAdjacent.lean\#L60}{\texttt{ACAdjacent.lean}}.
In \texttt{PrimeFactors.lean}, the theorem \href{https://github.com/metalica-program/NoetherianRings/blob/0b46b607845b74d61b0feba5cb01bc6e479e0425/PrimeFactors.lean\#L563}{\texttt{paperTwoFactors}}
proves \eqref{eq:G} and shows that $G(R/P_1)=\{0\}$ even though
$R/P_1$ is primitive on both sides. The proof uses the quotient rings themselves
and Mathlib's \texttt{Module.Injective}. The theorem
\href{https://github.com/metalica-program/NoetherianRings/blob/0b46b607845b74d61b0feba5cb01bc6e479e0425/PrimeFactors.lean\#L538}{\texttt{representatives\_iff}} shows that the test on representatives
in \href{https://github.com/metalica-program/NoetherianRings/blob/0b46b607845b74d61b0feba5cb01bc6e479e0425/RingResearch/ACTsutsui.lean\#L232}{\texttt{ACTsutsui.lean}} gives the same $G(R)$. The interpretation of
\cite{Ts} is separate. For Lemma~\ref{lem:dimrestriction}, the code proves
the restriction bound for the intervals used in the descent.

The sources are available at
\href{https://github.com/metalica-program/NoetherianRings/tree/0b46b607845b74d61b0feba5cb01bc6e479e0425}{\texttt{metalica-program/NoetherianRings}}
(commit \texttt{0b46b607}).
With Lean~4.36.0 and
\href{https://github.com/leanprover-community/mathlib4/commit/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{Mathlib revision \texttt{fc4f59e5}},
run \mbox{\texttt{lake build PrimeFactors}} from the Lean project root.

\paragraph{Acknowledgment.}
I thank Hisaya Tsutsui for pointing out an ambiguity concerning
the inclusion $J\subseteq\operatorname{Ann}_B(M)$ in the proof of
Lemma~\ref{lem:adjacent}.

\paragraph{Use of AI.}
Riki Kase selected the research questions and directed the investigation.
OpenAI's ChatGPT and Codex were used to develop the construction and
proofs, to prepare and check the Lean formalization, and to write the
English manuscript.

\end{document}